\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp detection windows for unbounded octave pole counts},pdfauthor={Robert Barritz}}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newcommand{\ee}{\mathrm e}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}
\PaperTitle{Sharp detection windows for unbounded octave pole counts}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{6 December 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Under a global pole count \(N(T)=O_g((1+T)^{1+p})\), \(p>0\), every fixed positive multiple of \(U^{p/(1+p)}\) detects exponentially large weighted positive mass in every sufficiently late forward window for each admissible expansion. A prescribed width detects the whole class exactly when its lower ratio to this power is positive. We give an exact criterion for arbitrary finite nonnegative octave envelopes \(a_j\), including unbounded bursts. If \(Q(T)^2=1+\sum_{2^j\le T}a_j^2\), the criterion is the vanishing of the iterated limit \(\lim_{\varepsilon\downarrow0}\limsup_{U\to\infty}Q(\varepsilon U/H(U))/H(U)\). The upper proof cancels a frequency prefix and damps the tail before selecting a phase. The converse scales the available occupancies before rounding and constructs one series negative on a subsequence of the prescribed closed windows. Two sparse examples show that the limiting lower ratio to an optimized window cost does not characterize detection.
\end{abstract}
\PaperAssuranceStatus{All proved results in this paper are formalized and verified in Lean. Theorem 1 is a candidate theorem, a provisional result supported by a written proof and a checked formal proof. AI reviewers examined the written argument and exposition. Further mathematical examination remains part of the assurance needed to treat the result as established. No qualified human mathematical reading is documented.}

\section{The cutoff criterion}
The power-count endpoint is a class-wide assertion about prescribed widths. Each member can have its own rate of growth and starting point. For irregular envelopes the exponent alone gives little information. A high, densely populated octave can be too expensive to cancel, yet it can be suppressed by a short positive average. The cutoff must therefore depend on the proposed window length.

Fix \(0<B<2\) and \(\theta<B\). The upper restriction on \(B\) retains the comparison class of \cite{octave,global}. An admissible expansion of a real locally integrable function on \([0,\infty)\) has the form
\[
 g(u)=\sum_\rho c_\rho \ee^{\rho u}+O_g(\ee^{\theta u}),
 \qquad \sum_\rho |c_\rho|<\infty .
\]
The remainder bound holds for all sufficiently large \(u\). Exponents are distinct and locally finite in height, have nonzero coefficients, and respect conjugation together with their coefficients. Real exponents have positive coefficients. The real parts lie in \([0,B]\) with supremum \(B\). In \(\Rea s>\theta\) each exponent above that line is an actual simple pole of the Laplace transform. Indeed, the partial fractions converge normally off the discrete spectrum, while the transform of the remainder is holomorphic there.

Let \(a_j\) be finite and nonnegative for every integer \(j\ge0\). For a member of \(\mathcal C(a)\) some admissible expansion satisfies, with one positive constant \(C_g\), the eventual bound
\[
 n_j=\#\{\rho:2^j\le\Ima\rho<2^{j+1}\}\le C_g 2^j a_j .
\]
Different exponents at a common ordinate count separately. Finite initial exceptions are allowed. In global counts, \(N(T)=\#\{\rho:0\le\Ima\rho\le T\}\) counts the distinct exponents of the chosen expansion, including each real exponent once. For \(T>0\) and \(U\ge1\) put
\[
 Q(T)=\left(1+\sum_{2^j\le T}a_j^2\right)^{1/2},
 \qquad I_\theta(U,h)=\int_U^{U+h}\ee^{-\theta u}g(u)_+\,du .
\]
Here \(Q(T)=1\) for \(T<1\). A positive finite width \(H\) detects the class if for each member there is \(d>0\) with \(I_\theta(U,H(U))\ge\ee^{dU}\) at every sufficiently late real \(U\).

\begin{theorem}[Arbitrary octave envelopes]\label{main}
For every positive finite prescribed width \(H\), detection of \(\mathcal C(a)\) is equivalent to
\begin{equation}\label{criterion}
 \lim_{\varepsilon\downarrow0}\limsup_{U\to\infty}
       \frac{Q(\varepsilon U/H(U))}{H(U)}=0 .
\end{equation}
The outer limit exists in \([0,\infty]\) by monotonicity. If it is positive, one member of \(\mathcal C(a)\) with zero remainder is strictly negative throughout a subsequence of the prescribed closed windows. The member can have unattained supremum \(B\) if \(H(U)\to\infty\) or \(\sum_j a_j^2=\infty\).
\end{theorem}

\begin{corollary}[Sharp power-count endpoint]\label{power}
In the admissible class under \(N(T)=O_g((1+T)^{1+p})\), \(p>0\), detection holds exactly when
\[
 \liminf_{U\to\infty} H(U)/U^{p/(1+p)}>0 .
\]
In particular every fixed positive multiple of the critical power detects the class.
\end{corollary}

The proof of Theorem~\ref{main} uses two different costs. The span needed to cancel the prefix is controlled by the squared octave counts. The span needed to damp the tail is proportional to \(U/T\), with a coefficient made small by taking the selected real part close to \(B\). For the converse, the same height scale allows enough interpolation nodes to force a sign, while keeping their total small enough for each new block to dominate the earlier blocks.

The bounded-envelope theorem \cite[Thm.~1]{octave} gives the exact condition \(H(U)/Q(U)\to\infty\). Its finite filter already covers arbitrary finite lists \cite[Lemma~1]{octave}. Its transfer uses a cutoff at \(U\), and its converse combines finite separation and a block construction with terminal trimming whose cost uses the bound on the envelope \cite[\S4]{octave}. Here the cutoff depends on \(H\), and the converse scales the available occupancies before rounding. Section~\ref{logcount} recovers the member-wise and prescribed-width \(T\log T\) bounds of \cite[Thm.~1]{global} and gives a direct converse. The classification in \cite[Theorem~1, p.~1]{global} invokes the obstruction from its local-density predecessor. Kadlec \cite[\S6.2]{kadlec} constructs an infinite series from superoscillatory blocks and gives finite-band width bounds in terms of reciprocal frequencies, following the shift averaging of Kozma and Oravecz \cite{ko}. The result here ties weighted positive mass at every late start to a prescribed octave envelope. The logarithmic integral used in the lower proof is classical; compare \cite{bm}. Pole exclusion with unrestricted remainders has a different threshold \cite[Thm.~1]{landau}.

\section{Detection by an adaptive frequency cutoff}

\paragraph{The finite filter.}
We use the finite-filter lemma of \cite[Lemma~1]{octave}, proved in Lean there, in the following form. For fixed \(K>0\) there is a fixed dyadic floor \(X_0\) such that a finite conjugate-symmetric target list in \(|\Rea s|\le K,\ |\Ima s|\ge X_0\) is annihilated by the transform \(\int\ee^{sv}\,d\mu(v)\) of a probability supported in \([0,L]\) in the predecessor’s forward normalization, where \(L\) is at most
\[
 O_K\!\left(1+\left(\sum_{j\ge0}(r_j/2^j)^2\right)^{1/2}\right).
\]
Here \(r_j\) counts the upper target occurrences in octave \(j\). The floor and span constant are independent of the list, and the zeros include multiplicities.

\begin{proposition}[Start-wise transfer]\label{transfer}
Fix a member \(g\in\mathcal C(a)\) with count constant \(C_g\). There is \(M>0\) depending only on \(B,C_g\) such that for each fixed \(0<\varepsilon\le1\) there are \(U_0,h_0,d>0\) with the following property. If \(U\ge U_0\), \(h_0\le h\le U\) and
\[
 M Q(\varepsilon U/h)\le h/8 ,
\]
then \(I_\theta(U,h)\ge\ee^{dU}\). The thresholds and rate may depend on the chosen expansion, \(\theta\), the envelope and \(\varepsilon\).
\end{proposition}

\begin{proof}
We adapt the shifted-target and phase-selection transfer of \cite[\S3, pp.~7--8]{octave}. Here the cutoff depends on the window, the real-part gap is chosen after the cutoff coefficient, and the tail is damped before choosing the phase.
Use \(K=B\). We first bound the span uniformly in the later selection of \(\beta_*+i\omega\), \(\omega\ge0\). For sources with ordinates \(\gamma\) above a fixed floor \(F_0>2|\omega|+2X_0+2\) and through height \(T\), use the three shifted targets
\[
  (\Rea\rho-\beta_*)+i(\gamma+k\omega),\qquad k=-1,0,1,
\]
and their conjugates. Raise \(F_0\) to ensure the eventual count applies. Each shift crosses at most one octave boundary, since \(\gamma>2|\omega|\). If \(p_j\) counts the used sources in octave \(j\), the normalized target count is at most \(3(p_{j-1}+p_j+p_{j+1})/2^j\). Its \(\ell^2\) norm is at most
\[
 3(1/2+1+2)\left(\sum_j(p_j/2^j)^2\right)^{1/2}.
\]
In particular, a shifted target above \(T\) is charged to its source, even at a dyadic boundary. No source above \(T\) enters the sum. Taking \(C_B\) as the filter span constant, we may fix \(M=C_B(1+21C_g/2)\). The floor \(F_0\) is chosen later, above the initial count exceptions, so the same \(M\) works for any selection.

\paragraph{Choose the cutoff and the selected pole.}
Fix the given \(\varepsilon\) and then take
\[
 0<\delta<\min\{B-\max(0,\theta),\,\varepsilon\log 2/512\},
 \qquad \sigma=B-\delta .
\]
The second bound on \(\delta\) makes the damping span, apart from the rounding term, less than \(h/8\). If any real exponent exceeds \(\sigma\), select the largest, with \(\omega=0\). Otherwise select an upper exponent above \(\sigma\) of least ordinate, breaking ties by largest real part. The supremum and local finiteness ensure the selection exists. In either branch \(B-\beta_*<\delta\) and \(\beta_*>\sigma>\theta\). The unwanted sources are the nonreal pairs above \(\sigma\), excluding the selected pair. In the real branch all real terms above \(\sigma\) are retained and positive.

Choose a fixed \(F\ge F_0\) with \(\ee^{16B/F}\le2\). Put \(T=\max(F,\varepsilon U/h)\). The finite filter on the unwanted high sources through \(T\) has span \(L_0\le M Q(\varepsilon U/h)+M Q(F)\le h/8+M Q(F)\).

\paragraph{Damp the tail before choosing the phase.}
Append \(N=\lceil4\delta U/\log 2\rceil\) uniform probabilities on \([0,16/T]\) by convolution. Their total span is at most \(64\delta h/(\varepsilon\log 2)+16/F<h/8+16/F\). Each shifted tail ordinate \(\gamma+k\omega\), for \(\gamma>T\), has modulus at least \(T/2\). At any such shifted argument \(s\), one uniform has multiplier bounded by
\[
 \left|\frac{\ee^{16s/T}-1}{16s/T}\right|
 \le\frac{1+\ee^{16B/F}}8\le\frac38 .
\]
Thus the convolved probability \(\mu\) has density at most \(T/16\), still has the prefix zeros, and each shifted tail moment has modulus at most \(\ee^{\delta L_0}2^{-N}\). The exponential factor pays for the real part on the original forward support.

For a nonreal selection write \(P(y)=\int\ee^{iyv}\,d\mu(v)\). Reweight by \(1+\cos(\omega v-\phi)\). The unnormalized selected moment is
\[
 P(\omega)+\tfrac12\ee^{-i\phi}P(2\omega)+\tfrac12\ee^{i\phi}.
\]
Its squared modulus averaged over the four quarter turns is \(|P(\omega)|^2+|P(2\omega)|^2/4+1/4\). Choose a phase with modulus at least \(1/2\). The mass of the nonnegative weight is at least the modulus of this moment and at most two. After normalization the selected modulus is at least \(1/4\). The four-phase argument uses only \(P(0)=1\) from the damped filter; zeros at \(i\omega\) or \(2i\omega\) cause no problem. It keeps the selected mode even if damping alone annulled its moment. Reweighting preserves every unwanted prefix zero through the three shifted zeros. The sum of the absolute weights of those three terms is two before normalization, so the unwanted tail moments are at most \(4\ee^{\delta L_0}2^{-N}\) and density is at most \(T/4\). For a real selection the three targets coincide and the unshifted zero suffices. Keep \(\mu\), of mass one, without reweighting.

\paragraph{Low pairs and the positive mass.}
After the reweighting step, for each unwanted \(0<\gamma\le F_0\), convolve with a two-point probability at \(0,\pi/\gamma\) with weights proportional to \(1,\ee^{-(\Rea\rho-\beta_*)\pi/\gamma}\). It cancels that pair. Cancellation of a nonreal selection would require \(\Rea\rho=\beta_*\) and \(\omega/\gamma\) an odd integer. Minimality of \(\omega\) gives \(\gamma\ge\omega\), so equality would be the excluded identical exponent. The finitely many factors preserve a fixed positive selected modulus bound \(p_g\) and add fixed span \(L_{\rm low}\). They do not raise the density cap. Their growth on the residual unwanted tail is at most \(\ee^{\delta L_{\rm low}}\).

Move the start to \(t\in[U,U+2\pi/\omega]\) so that the selected moment times \(c_*\ee^{i\omega t}\) is positive real. In the real branch use \(t=U\). The translated final probability, denoted by \(d\nu(v)\) in coordinates \(u=t+v\), fits in \([U,U+h]\) eventually: the displacement from \(U\) is at most \(h/4+O_g(1)\). Take \(h_0\ge1\) large enough to absorb the fixed part of this displacement. Absolute summability gives uniform convergence on the compact window, permitting termwise integration. The selected contribution to the average of \(\ee^{-\beta_*u}g(u)\) has a positive constant lower bound. Retained real terms are nonnegative. The unwanted prefix vanishes. The unwanted tail has absolute contribution at most
\[
 4\sum_\rho |c_\rho|\,\ee^{\delta(t+L_0+L_{\rm low})}2^{-N}
 =O_g(\ee^{-2\delta U}),
\]
since \(t+L_0+L_{\rm low}\le U+h\le2U\). The span of the uniforms is already paid for in their \(3/8\) multiplier bound. Terms of real part at most \(\sigma\) and the remainder tend to zero in the normalized average, bounded by \(O_g(\ee^{-(\beta_*-\sigma)U}+\ee^{-(\beta_*-\theta)U})\). These estimates use positivity, forward support and absolute summability.

For some \(c_g>0\), the density cap gives
\[
 c_g\le\int\ee^{-\beta_*(t+v)}g(t+v)\,d\nu(v)
 \le (T/4)\ee^{-(\beta_*-\theta)U} I_\theta(U,h).
\]
As \(h\ge1\), \(T\le F+U\). Every fixed \(d\) strictly between zero and \(\beta_*-\theta\) works after increasing \(U_0\) uniformly in \(h\).
\end{proof}

\paragraph{From one start to every late start.}
Suppose \eqref{criterion} holds. Since \(Q\ge1\), \(H(U)\to\infty\). Set \(h=\min(H(U),U)\). Since \(H(U)\to\infty\), this width eventually satisfies \(h\ge h_0\). When \(H(U)>U\) the capped ratio is \(Q(\varepsilon)/U\), so the double limit is unchanged. For each member fix \(M\) from Proposition~\ref{transfer}, then choose a fixed \(0<\varepsilon\le1\) for which the upper limit of the capped ratio is less than \(1/(8M)\). With this single \(\varepsilon\) fixed, the proposition gives one rate and onset for all sufficiently late real starts. Positivity of the integrand allows enlarging \(h\) to \(H(U)\).

\section{A single series with negative windows}
We use the interpolation and finite separation argument of \cite[\S4, pp.~8--9]{octave}. The moving cutoff allows the occupancies to be scaled before rounding, replacing trimming whose cost depends on the envelope bound.

\begin{lemma}[Finite sign separation]\label{separation}
Let \(h\ge1\) and let a finite sequence \(b_j\ge0\), \(j\ge1\), have Euclidean norm \(56h\). Set \(X_j=2^j\) and \(m_j=\lfloor X_j b_j\rfloor\). In each band with \(m=m_j>0\) use \(m\) equally spaced nodes on
\[
 [X_j,X_j+w_j],\qquad w_j=m_j/(64h),
\]
including both endpoints for \(m\ge2\) and using only \(X_j\) for \(m=1\). In the latter case the band still has width \(1/(64h)\). Put \(Z=\sum_jm_j\). There is a real trigonometric polynomial \(P\) on these frequencies and their negatives, with total exponential coefficient mass at most one, such that \(P(v)\ge\ee^{-12Z}\) on \([0,h]\).
\end{lemma}

\begin{proof}
Rounding changes the normalized vector by Euclidean norm at most \((\sum_{j\ge1}4^{-j})^{1/2}<2\). Thus \(Z\ge1\) and the rounded norm is at least \(56h-2\). Each \(w_j\le7X_j/8\), so the bands are disjoint and lie in their assigned octaves.

For any probability \(\nu\) on \([0,h]\), put \(F(z)=\int\ee^{izv}\,d\nu(v)\). This function has modulus at most one in the upper half-plane and \(F(i)\ge\ee^{-h}\). The submean inequality for \(\log|F|\) at \(i\), transported from the disk, followed by Fatou's lemma for the nonnegative loss, gives
\[
 \int_{\mathbb R}-\log|F(x)|\,\frac{dx}{\pi(1+x^2)}\le h .
\]
The map from the disk sends its center to \(i\) and its angular boundary measure to the displayed Poisson measure. Fatou's lemma allows boundary zeros.

Suppose all node values have modulus at most \(\ee^{-10Z}\). The sum of the absolute Lagrange basis values on a band is at most \((2e)^{m-1}\), since for \(m\ge2\) the \(i\)-th value is at most \((m-1)^{m-1}/(i!(m-1-i)!)\). For \(m=1\) the basis is one. The real and imaginary interpolation remainders together are at most \(2(hw_j)^m/m!\), because \(|F^{(m)}|\le h^m\) on the real line. Therefore
\[
 |F(x)|\le (2e)^{m-1}\ee^{-10Z}+2(e/64)^m<\ee^{-m}
 \qquad (X_j\le x\le X_j+w_j).
\]
For example, after multiplying by \(\ee^m\) the two terms are at most \(128^{-m}\) and \(2(9/64)^m\). Here \(1\le m\le Z\), \(2<e<3\) and \(m!\ge(m/e)^m\). On the same interval \(\pi(1+x^2)\le16X_j^2\), since \(X_j\ge2\) and its upper endpoint is at most \(15X_j/8\). On the real line the loss is nonnegative, so its integral is bounded below by the contribution from these bands. The total loss would be at least
\[
 \sum_j \frac{m_jw_j}{16X_j^2}
 \ge\frac{(56h-2)^2}{1024h}>2h .
\]
The estimate is valid when one band carries all the energy.

Thus each probability has at least one node with modulus exceeding \(\ee^{-10Z}\). The convex hull of the vector \((\cos(\gamma v),\sin(\gamma v))_{\gamma}\) on the closed interval is compact. Its points are probability barycenters and have norm at least \(\ee^{-10Z}\). The unit direction toward its closest point to zero has scalar product at least this distance with every vector in the hull. The sum of the moduli of the exponential coefficients is at most \(\sqrt Z\), by Cauchy--Schwarz applied to the \(Z\) pairs of components of the unit vector. Dividing the polynomial by \(\sqrt{2Z}\) therefore gives coefficient mass at most one. The lower bound is at least \(\ee^{-12Z}\), including at the endpoints.
\end{proof}

\paragraph{Allocate the nodes before choosing the series coefficients.}
Let the double limit in \eqref{criterion} be \(D\in(0,\infty]\), and choose fixed \(0<r<D\). First consider \(H(U)\to\infty\). For each fixed \(\varepsilon>0\) there are arbitrarily late starts with \(Q(\varepsilon U/H(U))>rH(U)\). At a given stage fix the first unused octave \(s\ge1\) before choosing the start. At such a start write \(h=H(U)\) and \(T=\varepsilon U/h\). Since \(s\) is fixed and \(h\to\infty\), sufficiently late qualifying starts have \(h\ge1\) and
\[
 A^2=\sum_{\substack{j\ge s\\2^j\le T}}a_j^2
 >r^2h^2-1-\sum_{j<s}a_j^2\ge r^2h^2/4 .
\]
Set \(b_j=56h a_j/A\) on this range and zero elsewhere. Then \(b_j\le112a_j/r\), with the same constant at all stages. Applying Lemma~\ref{separation} gives \(P\) with
\[
 Z=\sum_j\lfloor 2^jb_j\rfloor
 \le 56h\Big(\sum_{2^j\le T}4^j\Big)^{1/2}
 \le (112/\sqrt3)hT=(112/\sqrt3)\varepsilon U .
\]
This is where scaling before rounding matters. It controls the number of nodes even if one octave has an arbitrarily large allowed count.

\paragraph{Assemble the negative windows.} We use the block recursion of \cite[\S4, p.~9]{octave}, with the bound \(Z_n=O(\varepsilon_n U_n)\) in place of its \(o(U_n)\) estimate.
Fix \(\max(0,\theta)<\beta_0<\beta_1<\dots\uparrow B\). At stage \(n\), after fixing all earlier data and the first unused octave, take
\[
 E_0=0,\qquad d_n=2^{-n}\ee^{-B(E_{n-1}+1)}.
\]
With the fresh octaves and \(d_n\) fixed, choose \(\varepsilon_n\downarrow0\) from the real-part gap so that \(12(112/\sqrt3)\varepsilon_n<(\beta_n-\beta_{n-1})/2\). Choose \(U_n>E_{n-1}\) from the arbitrarily late qualifying starts so that the preceding allocation applies and
\[
 d_n\ee^{(\beta_n-\beta_{n-1})U_n-12Z_n}\ge3 .
\]
Write \(h_n=H(U_n)\), \(E_n=U_n+h_n\) and \(P_n\) for the resulting polynomial. Define
\[
 g(u)=-\sum_{n\ge1} d_n\ee^{\beta_n u}P_n(u-U_n).
\]
On \([U_n,E_n]\) the new block is at most \(-3\ee^{\beta_{n-1}u}\), the earlier blocks have modulus at most \(\ee^{\beta_{n-1}u}\), and all later blocks have total modulus at most \(\sum_{k>n}2^{-k}\). Thus the sign is strictly negative on the entire closed window. The exponential coefficient mass is summable and the series converges uniformly on compact intervals. Each stage retains at least one pair because its polynomial is strictly positive. Discarding zero coefficients cannot increase the counts. Disjoint octave ranges ensure local finiteness and the single count constant \(112/r\). The same series has zero remainder, unattained supremum \(B\) and actual simple poles, by normal convergence of its partial fractions off the spectrum. The argument also works on any prescribed subsequence on which \(h\to\infty\) and the stated frequency-budget inequalities hold at arbitrarily late starts for every fixed \(\varepsilon\).

\paragraph{Bounded-width subsequences.}
If \(H\) does not tend to infinity, there are arbitrarily late starts with \(H(U)\le M_0\) for some finite \(M_0\). Choose a frequency \(0<\omega<1\) with \(\omega M_0<\pi/2\), extract a converging subsequence of starting phases modulo \(2\pi\), and choose a constant phase so that the limiting arcs lie inside a negative half-period. One pair \(\ee^{Bu}\cos(\omega u+\phi)\) then works. It attains \(B\) and has no exponents in the counted octaves. If the envelope square sum diverges, an unattained-top example follows on the same bounded-width subsequence. For \(h=\max(1,M_0)\) choose a fresh finite octave range of norm \(A\ge h\) at each stage, set \(b_j=56h a_j/A\), and fix the resulting finite block before the next start. Its node count is then fixed, so choosing the start sufficiently late gives the same domination inequality. Work on windows of length \(h\), which contain the prescribed shorter windows. This completes both conclusions of Theorem~\ref{main}.

\section{Power counts and sparse bursts}

\paragraph{The critical power.}
For \(a_j=2^{pj}\), \(p>0\), the octave condition and the global \(T^{1+p}\) bound are equivalent. One direction bounds a band by the count at its upper endpoint. In the other direction the sum of the octave bounds is geometric, and the full bound for the last octave bounds any terminal prefix. Finite initial exceptions add a constant. Also \(Q(T)\asymp_p \max(1,T^p)\). If \(H(U)\ge cU^{p/(1+p)}\) eventually for some \(c>0\), then
\[
 \limsup_{U\to\infty} Q(\varepsilon U/H(U))/H(U)
 \ll_p \varepsilon^p c^{-(1+p)} .
\]
If the lower ratio is zero, along a subsequence \(H(U)/U^{p/(1+p)}\to0\). For each fixed \(\varepsilon>0\) the cutoff tends to infinity there and \(\varepsilon^p U^p/H(U)^{p+1}\to\infty\). Theorem~\ref{main} proves Corollary~\ref{power}. The limiting operation in \eqref{criterion} is what permits every positive constant at the endpoint.

\paragraph{A burst that can be bypassed.}
For \(k\ge1\) let \(j_k=2^k\), \(X_k=2^{j_k}\), \(A_k=2^{\lfloor j_k/3\rfloor}\), and put \(a_{j_k}=A_k\) with zero elsewhere. At \(U_k=X_kA_k\) prescribe \(H(U_k)=A_k\); at all other starts prescribe \(H(U)=U\). For fixed \(0<\varepsilon<1\), the cutoff \(\varepsilon X_k\) lies below the burst, and its square-root budget is \(O(1+A_{k-1})=o(A_k)\). At the other starts the cutoff is the constant \(\varepsilon\). Thus \(H\) detects the whole class. Since \(U_k<X_{k+1}\) for large \(k\), \(H(U_k)/Q(U_k)\to1\).

Even the optimized cost
\[
 R(U)=\inf_{T>0}\{Q(T)+U/T\}
\]
has \(H(U_k)/R(U_k)\to1\). If \(T<X_k\) the term \(U_k/T\) is at least \(A_k\), and otherwise \(Q(T)\ge A_k\). Taking \(T\) up to \(X_k\) from below gives \(R(U_k)\le A_k+O(1+A_{k-1})\). Thus detection can occur without a diverging ratio to this cost.

\paragraph{Two kinds of exceptional starts.}
Put \(a_{j_k}=a_{j_k+1}=A_k\), with zero elsewhere. These pairs of octaves are disjoint. For \(k\ge2\) prescribe width \(A_k\) at both \(U_k=X_kA_k\) and \(V_k=X_kA_k^2\), and use \(H(U)=U\) at other starts. For a fixed \(0<\varepsilon<1\), the cutoff at \(U_k\) lies below the burst, and the ratio in \eqref{criterion} there tends to zero. Proposition~\ref{transfer} gives exponential positive mass at these starts for each member. At \(V_k\) the cutoff is \(\varepsilon X_kA_k\), which eventually includes both current octaves and no later one. The ratio tends to \(\sqrt2\). The converse can restrict its choice of bad starts to the \(V_k\). Thus one series has exponential positive mass at the late \(U_k\) and strict negativity on a subsequence of the \(V_k\).

For this same envelope \(R(U_k)\sim A_k\), by the split at \(X_k\) from the first example. At \(V_k\), cutoffs \(T<2X_k\) cost at least \(A_k^2/2\) in the term \(V_k/T\), and \(T\ge2X_k\) gives \(Q(T)\ge\sqrt2 A_k\). Taking \(T=X_{k+1}/2\) gives \(Q(T)\sim\sqrt2 A_k\) and \(V_k/T=o(A_k)\), so \(R(V_k)\sim\sqrt2 A_k\).

For any \(c>0\), prescribe \(cA_k\) only at the \(U_k\) and \(U\) elsewhere. This width detects by \eqref{criterion}, taking \(\varepsilon<c\). Prescribe instead \(c\sqrt2 A_k\) only at the \(V_k\) and \(U\) elsewhere. For each fixed \(\varepsilon>0\), the cutoff there eventually includes exactly the first \(k\) bursts, and the ratio in \eqref{criterion} tends to \(1/c\). This width fails to detect. Both prescriptions have \(\liminf_{U\to\infty}H(U)/R(U)=c\). Indeed \(R(U)=o(U)\), by using any fixed \(T\) in its infimum and then sending \(T\) to infinity. Likewise, widths \(A_k\) only at one or the other family of starts, with width \(U\) elsewhere, both have \(\liminf H(U)/Q(U)=1/\sqrt2\) and have opposite detection outcomes. Between bursts \(Q(U)=o(U)\), since once \(U\) reaches \(X_k\), the included budget is at most \(O(A_k)\) until the next burst.

\paragraph{The global logarithmic count.}\label{logcount}
With \(a_j=j+1\), summing the octave bounds gives \(N(T)=O_g((1+T)\log(2+T))\), and bounding each octave by the global count at its upper endpoint gives the reverse inclusion. Here \(Q(T)\asymp(1+\log(2+T))^{3/2}\). Proposition~\ref{transfer} with \(\varepsilon=1\) gives a member-dependent width \(h=8M Q(U)\) for all late starts. For a prescribed width, \(H(U)/Q(U)\to\infty\) implies \eqref{criterion}. If this ratio does not diverge, there is a subsequence with \(H(U)\le C Q(U)\). If it has bounded widths on a further subsequence, \(Q\ge1\) gives failure. Otherwise, for every fixed \(\varepsilon>0\), \(\log(\varepsilon U/H(U))/\log U\to1\) there, so \(Q(\varepsilon U/H(U))/Q(U)\to1\). This uses the exact sum of the first squares for \(Q\). Hence the double limit is at least \(1/C\). This proves the prescribed-width converse directly in the global-count class.

\paragraph{Recovery of the bounded case.}
For bounded \(a_j\), if \(H(U)/Q(U)\to\infty\), then \eqref{criterion} follows from monotonicity of \(Q\). Otherwise on an unbounded sequence \(H\le C Q(U)\). A bounded-width subsequence immediately fails the criterion. Along a subsequence with \(H\to\infty\), lowering the cutoff from \(U\) to \(\varepsilon U/H\) deletes \(O(1+\log H+|\log\varepsilon|)\) octaves for each fixed \(\varepsilon\). The deletion costs \(o(H^2)\) in squared norm, so the remaining ratio has lower limit at least \(1/C\). This recovers the prescribed-width statement of \cite[Thm.~1]{octave}.

\section*{Scope, further extensions, and assurance}
The criterion concerns the stated expansion class with a controlled time-domain remainder. The lower examples use free spectral coefficients. The proof supplies no automatic arithmetic realization and does not replace the remainder assumption with meromorphic continuation alone.

\paragraph{Research standard, status and verification.}
All proved results in this paper are formalized and verified in Lean. Theorem 1 remains a candidate theorem under the author's published research and verification protocol, the AI Assisted Mathematical Research Public Release Standard (AIM-R v2.6, editorial edition 2 \cite{aimr}). The finite positive filter is imported from a Lean-verified result \cite[Lemma~1]{octave}. The support archive maps the checked Revision 2 statements to this edition and records a separate source replay on a second host, reusing matched predecessor modules and rebuilding the rest. The report explains where the written and formal proofs use different arguments. The audit found only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The exposition follows \cite{read}.

Robert Barritz directed the research and is responsible for corrections. GPT developed the adaptive-cutoff argument and its formalization. Codex prepared the paper and reproduced the formal checks. Claude (Anthropic) suggested the original investigation and provided adversarial AI review of the manuscript. The reviewers belong to model families that contributed to the work. No qualified human mathematical examination is documented. The companion \texttt{unbounded-octaves-v1-support.zip} contains the editable sources and the Verification and Reproducibility Report at \texttt{verification/report.pdf}. Comments, questions and corrections are welcome at \url{https://tally.so/r/XxVr7O}. Please identify the version and statement or page.

\end{document}